\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.18in,right=1.18in,top=1.06in,bottom=1.05in,
            headheight=16pt,headsep=18pt,footskip=30pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,booktabs,graphicx,xcolor}
\definecolor{Ink}{HTML}{172F41}
\definecolor{Sea}{HTML}{00675F}
\definecolor{Slate}{HTML}{446173}
\definecolor{Pale}{HTML}{BED0D4}
\usepackage[colorlinks,linkcolor=Sea,urlcolor=Sea,citecolor=Sea,
  bookmarksnumbered=true,pdfdisplaydoctitle=true,unicode=true]{hyperref}
\hypersetup{pdfauthor={Silas Hokanson}}
\makeatletter
\let\journal@bib\thebibliography
\renewcommand{\thebibliography}[1]{%
  \journal@bib{#1}%
  \small\setlength{\itemsep}{3.2pt plus 1pt minus 1pt}%
  \setlength{\parsep}{0pt}\setlength{\parskip}{0pt}}
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {-3ex \@plus -1ex \@minus -.2ex}{1.3ex \@plus .2ex}%
  {\normalfont\Large\bfseries\color{Ink}\raggedright}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {-2.5ex \@plus -1ex \@minus -.2ex}{.85ex \@plus .2ex}%
  {\normalfont\large\bfseries\color{Ink}\raggedright}}
\renewcommand{\subsubsection}{\@startsection{subsubsection}{3}{\z@}%
  {-2.2ex \@plus -.5ex}{.65ex}%
  {\normalfont\normalsize\bfseries\color{Ink}\raggedright}}
\def\ps@journal{%
 \def\@oddhead{\vbox{\hbox to \textwidth{\color{Slate}\sffamily\footnotesize
  \ShortTitle\hfil\thepage}\vskip4pt\hbox to \textwidth{\color{Pale}\rule{\textwidth}{.45pt}}}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{}\let\@evenfoot\@oddfoot}
\makeatother
\newtheoremstyle{paper}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
 {\itshape}{}{\color{Ink}\bfseries}{.}{.5em}{}
\newtheoremstyle{exampletext}{8pt plus 2pt minus 2pt}{8pt plus 2pt minus 2pt}
 {\normalfont}{}{\color{Ink}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{exampletext}

\providecommand{\TypesetTitle}{\PaperTitle}
\newcommand{\PaperFront}{%
 \thispagestyle{empty}
 \noindent{\color{Sea}\rule{.145\linewidth}{2.5pt}}\par
 \vspace{1.25em}
 {\color{Ink}\raggedright\fontsize{23}{26.4}\selectfont\bfseries\noindent\TypesetTitle\par}
 \vspace{.8em}
 \noindent{\color{Slate}\sffamily\small\PaperByline\par}
 \vspace{.25em}
 \noindent{\color{Slate}\sffamily\footnotesize License: CC BY 4.0\par}
 \vspace{1.5em}
 \begingroup
 \setlength{\leftskip}{.04\linewidth}
 \setlength{\rightskip}{.04\linewidth}
 \noindent{\color{Sea}\sffamily\bfseries\small Abstract}\par
 \vspace{.32em}
 \noindent\PaperAbstract\par
 \endgroup
 \vspace{.65em}
 \noindent{\color{Pale}\rule{\linewidth}{.5pt}}\par
 \vspace{.42em}}
\newcommand{\PaperTitle}{Counterexamples to the discrete singularity conjecture: finite random walks on lattices with absolutely continuous hitting measures}
\newcommand{\PaperByline}{Silas Hokanson, with GPT~6.3 Astra, Gemini Neon and Claude}
\newcommand{\ShortTitle}{Hitting measures on flags}
\newcommand{\PaperAbstract}{%
Let \(\Gamma\) be an irreducible lattice in a connected semisimple real Lie group
with finite center, no compact factors and real rank at least four.
We construct symmetric, finitely supported random walks generating \(\Gamma\)
whose hitting measures on the full Furstenberg boundary are equivalent to
the compact-invariant probability and have densities arbitrarily close to
one in \(L^2\). The weights can be rational, and the density conclusions
persist under small changes of the weights. This gives counterexamples
to the discrete singularity conjecture, including on \(\mathrm{SL}_5(\mathbb Z)\).
We truncate a discretization with a time variable, correct its proper flag
marginals and prove a weighted square-summability estimate for the Green
function. The proof uses cancellation on rank-one flag fibers and the
nonzero drift of an Iwasawa cocycle.}
\renewcommand{\TypesetTitle}{Counterexamples to the discrete\\singularity conjecture: finite\\random walks on lattices with\\absolutely continuous\\hitting measures}

\hypersetup{pdftitle={\PaperTitle}}
\begin{document}
\pagestyle{journal}
\PaperFront
\section{Introduction}\label{lattice-intro}

Consider the integer matrices in \(\mathrm{SL}_5(\mathbb R)\) acting on
complete flags
\[
  V_1\subset V_2\subset V_3\subset V_4\subset\mathbb R^5,
  \qquad \dim V_j=j .
\]
For every \(\epsilon>0\) there is a symmetric probability law on finitely
many such matrices, generating \(\mathrm{SL}_5(\mathbb Z)\), whose
hitting measure has a density \(f\) with respect to rotation-invariant
probability \(m\) satisfying
\begin{equation}\label{lattice-goal}
       f>0\quad m\text{-almost everywhere},\qquad
       \|f-1\|_{L^2(m)}<\epsilon .
\end{equation}
The law can give positive mass to any prescribed finite list of matrices.
The example uses the fact that \(\mathrm{SL}_5(\mathbb Z)\) is a lattice
\cite[Theorem 7.0.1]{lattice-morris}. The real rank is four. To see
that the quotient is noncompact, consider the shortest nonzero vector
of the row lattice \(\mathbb Z^5g\). Its length is bounded below on
compact sets in the quotient by lifting locally to compact sets of
matrices. It tends to zero along
\(g=\operatorname{diag}(e^{-t},e^t,1,1,1)\) as \(t\to\infty\).

\subsection{Statement and context}

Let \(G\) be a connected semisimple real Lie group with finite center and
no compact factors. Write \(r\) for its real rank, the dimension of a
maximal real split torus. Fix a maximal compact subgroup \(K\), a minimal
parabolic subgroup \(P\) and the \(K\)-invariant probability \(m\) on
the Furstenberg boundary \(X=G/P\). We use the full real flag space.
A lattice is a discrete subgroup of finite covolume. We call a lattice
irreducible if its image in the adjoint group projects densely onto the
product complementary to each simple factor. For simple \(G\) this
condition is automatic.

For a law \(\mu\) on a discrete group \(\Gamma<G\), a stationary
probability on \(X\) satisfies
\[
    \nu=\sum_{g\in\Gamma}\mu(g)g_*\nu .
\]
For the generating laws on lattices considered here this probability
is unique. For independent steps \(g_j\) of law \(\mu\),
\((g_1\cdots g_n)_*\nu\) tends almost surely to a point mass. The law
of its point is \(\nu\), the hitting measure. We recall the precise
input in Section~\ref{lattice-basics}.

\begin{theorem}\label{lattice-main}
Suppose \(r\ge4\) and \(\Gamma<G\) is an irreducible lattice.
For every finite \(S_*\subset\Gamma\) and every \(\epsilon>0\) there is
a finitely supported probability \(\mu\) on \(\Gamma\) with the following
properties.
\begin{enumerate}
\item The weights are rational and \(\mu(g)=\mu(g^{-1})\).
The support contains \(S_*\cup\{e\}\) and generates \(\Gamma\)
as a semigroup.
\item The hitting measure on \(X\) is \(f\,dm\) with
\eqref{lattice-goal}.
\item There is a relatively open neighborhood of \(\mu\) in the
simplex of probabilities on its support for which the same density
conclusions hold, including for nonsymmetric laws.
\end{enumerate}
\end{theorem}

Kaimanovich and Le Prince conjectured singularity for every finitely
supported law in the setting of matrix products
\cite[p.~3 of the preprint]{lattice-klp}. Without discreteness there are
absolutely continuous examples
\cite{lattice-bps,lattice-bourgain,lattice-bqreg,lattice-lequen}.
We consider the form of the conjecture for discrete subgroups
\cite[Conjecture 1.1]{lattice-kz}. The Main Theorem of
\cite{lattice-klp} gives singular examples with symmetric finite support
in every finitely generated Zariski-dense subgroup of
\(\mathrm{SL}_d(\mathbb R)\). In particular both behaviors occur on
\(\mathrm{SL}_5(\mathbb Z)\).

There are two useful comparisons for absolute continuity. Benoist and
Quint \cite[Theorem 1.2]{lattice-bqreg} construct finitely supported
symmetric laws generating topologically dense subgroups, with densities
of any prescribed finite order of differentiability. Classical
discretizations due to Furstenberg and to Lyons and Sullivan realize
\(m\) itself on lattices with infinite support, as reviewed in
\cite[\S1.4(iii)]{lattice-bqreg}. For cocompact lattices, Anderson-Sackaney,
de Laat, Samei and Wiersma \cite[Theorem 1.5]{lattice-alsw}
obtain full-support discretizations with moments of all orders for
prescribed locally bounded subadditive lengths, starting for example
from a compactly supported smooth density positive near the identity
on \(G\).

Theorem~\ref{lattice-main} answers the discrete existence question in
\cite[\S1.4(vi)]{lattice-bqreg} and contradicts the discrete singularity
conjecture as formulated in \cite[Conjecture 1.1]{lattice-kz}.
In rank one the discrete conjecture is known in many cases, including
all discrete Zariski-dense subgroups of \(\mathrm{SL}_2(\mathbb R)\)
\cite{lattice-benard}; see also
\cite{lattice-glj,lattice-kt,lattice-bogachev}. Our examples have real
rank at least four.
The support may grow with \(\epsilon^{-1}\) and with \(S_*\).
The result leaves the lower ranks and general reducible lattices aside.

\begin{corollary}\label{lattice-classification}
Let \(G\) be simple of real rank at least four under the preceding
hypotheses and let \(\Gamma<G\) be discrete and Zariski dense in the
adjoint representation. The following are equivalent.
\begin{enumerate}
\item \(\Gamma\) has finite covolume.
\item The conclusions of Theorem~\ref{lattice-main} hold for \(\Gamma\)
for all \(S_*,\epsilon\).
\item Some probability on \(\Gamma\) whose support generates it as a
group has a stationary probability on \(X\) that is not singular to \(m\).
\end{enumerate}
\end{corollary}

\begin{proof}
The first implication is Theorem~\ref{lattice-main}, and the second
is immediate. For the converse, the adjoint group has Kazhdan's
property \((T)\) by \cite[Theorem 13.2.4]{lattice-morris}.
A finite central quotient preserves discreteness, finiteness of
covolume and the action on the flag. Apply the infinite-covolume
singularity theorem of Kim and Zimmer \cite[Theorem 1.2]{lattice-kz}
in that quotient. It requires neither moments nor symmetry.
For symmetric laws the obstruction is also proved by Lee, Tiozzo and
Van Limbeek \cite[Theorem 1.2]{lattice-ltv}.
\end{proof}

Besides standard structure theory and analysis, the proof of
Theorem~\ref{lattice-main} uses five published results, namely
Borel density \cite[Corollary 4.5.6]{lattice-morris},
uniqueness of the stationary probability with almost sure convergence
to a point mass \cite[(8.2), Proposition 9.1(a) and \S9.2]{lattice-bq},
finite generation of lattices \cite[Corollary 1.6]{lattice-gs},
the strong spectral gap for irreducible lattices
\cite[\S1.1, discussion after Theorem 1.1]{lattice-beg}
and the exponential decay of matrix coefficients
\cite[Theorem 3.4]{lattice-km}, while
Corollary~\ref{lattice-classification} uses in addition property \((T)\)
\cite[Theorem 13.2.4]{lattice-morris} and the theorem of Kim and Zimmer
\cite[Theorem 1.2]{lattice-kz}, which is a preprint.

\subsection{How the construction works}

We first construct a probability on pairs \((j,g)\) consisting of
a positive integer time and a lattice element. The marginal on the
group fixes \(m\), and the time has exponential tails. Restriction to
\(j\le L\) gives finite support. Even a small perturbation of a
stationary equation can change the measure class, so truncation
requires a quantitative argument.

Two estimates enter that argument. First, on functions lifted from
proper flags, we obtain a bounded inverse for the compression of the
stationary equation off constants. This permits us to correct an
initial density so that its defect has mean zero on every rank-one
fiber. Second, if \(q\) has this cancellation and a little Sobolev
regularity, then for any finite array \(a\)
\[
 \left\|\sum_g a(g)\frac{d g_*(q\,m)}{dm}\right\|_2^2
 \ \ll_s\ \|q\|_{H^s}^2\sum_g |a(g)|^2 e^{D(g)} .
\]
Here \(D\) is the sum of the positive restricted roots, with
multiplicities, evaluated on the Cartan projection. The weight is
already needed for the squared norm of a single translated constant.

Taking \(a=\sum_{n=0}^N\mu^{*n}\) makes the left side telescope for a
stationary defect. To control the right side we introduce \(r\) Fourier
variables for the Iwasawa cocycle and a discount for the time \(j\).
We correct the defect for all small frequencies. The resulting scalar
denominator has a linear imaginary part along the drift and quadratic
real part in the transverse variables. The reciprocal is locally
square integrable when \(r-1>2\). A positivity argument bounds the
weighted Green function using only finite sums until convergence has
been proved.

\section{Flags and spectral input}\label{lattice-basics}

\subsection{Reduction and stationary probabilities}

We work in the adjoint group until the end of the proof, writing \(G\)
and \(\Gamma\) for the images. The quotient by the center is proper,
has finite fibers and maps a lattice to a lattice. Minimal parabolics
contain the center, and the quotient identifies both full and partial
flags with their images. We explain the lift of the probabilities
in Section~\ref{lattice-finish}.

The adjoint group is the identity component of the real points of its
connected adjoint algebraic group. By Borel density
\cite[Corollary 4.5.6]{lattice-morris}, \(\Gamma\) is Zariski dense,
since there is no compact factor. The full flag variety of the real
points is the same \(X\). Indeed the real minimal parabolic meets every
component by the Iwasawa decomposition for the real points, or by the
open opposite cell, which is dense and lies in the orbit of the identity
component. For any law whose support generates \(\Gamma\) as a semigroup,
\cite[(8.2), Proposition 9.1(a) and \S9.2]{lattice-bq} give uniqueness
and almost sure convergence to a point mass as in the introduction.
Here (8.2) identifies the flag in that proposition with the full flag
over \(\mathbb R\). The limit point has the stationary distribution by
taking expectations. This input applies also to the infinite reference
law. Uniqueness descends to any flag quotient. A stationary measure there
can be lifted to a probability using the compact-invariant conditional
measures, and Ces\`aro averaging its translates by convolution powers
gives a stationary lift by weak compactness.

\subsection{Cartan and Iwasawa coordinates}

Use a Cartan involution \(\vartheta\) fixing \(K\) and an Iwasawa
decomposition \(G=KAN\), with \(\mathfrak a=\operatorname{Lie}(A)\),
\(M=Z_K(A)\), \(P=MAN\) and \(X=K/M\). We use the standard structure
theory in \cite[\S5.7]{lattice-bq} and
\cite[Chapter VII, Theorem 7.40 and Propositions 7.78--7.83]{lattice-knapp}.
Let \(\alpha_1,\ldots,\alpha_r\) be the simple restricted roots, chosen
indivisible, and \(m_\beta=\dim\mathfrak g_\beta\) the multiplicity of
a restricted root, zero for absent roots. Put
\[
 \varpi_i(\alpha_j^\vee)=\mathbf 1_{\{i=j\}},\qquad
 \mathsf A_{ij}=\alpha_i(\alpha_j^\vee),\qquad
 Q_i=m_{\alpha_i}+2m_{2\alpha_i},
\]
where \(\alpha_j^\vee\) is the coroot. Then
\[
       2\rho=\sum_{\beta>0}m_\beta\beta=2\sum_i Q_i\varpi_i .
\]
Indeed the simple reflection \(s_i\) permutes the positive roots other
than \(\alpha_i,2\alpha_i\), preserving multiplicities, and negates
these exceptional roots when present.

Let \(P_i\) be generated by \(P\) and a representative of \(s_i\).
Write \(X_i=G/P_i\) and \(m_i\) for the projected probability. The
fibers of \(X\to X_i\) are copies of the rank-one flag \(P_i/P\) in
compact frames. They have the conditional probabilities transported
from the \(K\cap P_i\)-invariant probability on \(P_i/P\). Write \(E_i\)
for conditional expectation onto \(X_i\), viewed on \(X\) by pullback.
Set
\begin{equation}\label{lattice-spaces}
 \mathcal C=\bigcap_i\ker E_i,\qquad
 \mathcal W=\mathcal C^\perp\cap L^2_0(X,m),\qquad
 Q=\operatorname{proj}_{\mathcal W}.
\end{equation}
The subscript \(0\) indicates mean zero. Use the ordinary Sobolev scale
\(H^s\) on \(X\) given by \((1+\Delta_K)^{s/2}\), where \(\Delta_K\)
is the nonnegative Laplacian from a bi-invariant metric on \(K\)
acting on right \(M\)-invariant functions. The lift to \(K\) is
isometric for normalized measures. This is an elliptic scale on \(X\).
Orthogonal projections onto closed \(K\)-invariant subspaces commute
with its spectral projections. We use Hilbert space interpolation on
this scale, which follows by the three-lines theorem in a spectral
basis.

Let \(\kappa(g)\) belong to the closed positive chamber with
\(g\in K\exp\kappa(g)K\), and define \(\sigma(g,kP)\) by
\(gk\in K\exp\sigma(g,kP)N\). Put
\begin{align*}
 H_i(g)&=\varpi_i(\kappa(g)), &D(g)&=2\rho(\kappa(g)),\\
 B_g(x)&=-\sigma(g^{-1},x), & b_{g,i}(x)&=\varpi_i(B_g(x)).
\end{align*}
We use natural logarithms. The inverse-action cocycle satisfies
\(b_{gh}(x)=b_g(x)+b_h(g^{-1}x)\). In compact frames the derivative
of \(g^{-1}\) on the flag is given by the parabolic factor acting on
\(\mathfrak g/\mathfrak p\). The unipotent part has determinant one,
and the split weights are the negative roots. Thus
\begin{equation}\label{lattice-jac}
 J_g(x)=\frac{dg_*m}{dm}(x)=e^{2\rho(B_g(x))}
       =\exp\left(2\sum_iQ_i b_{g,i}(x)\right).
\end{equation}
For \(t\in\mathbb C^r\), with the dot product extended bilinearly,
\[
    \pi_t(g)q(x)=J_g(x)e^{\,\mathrm i t\cdot b_g(x)}q(g^{-1}x)
\]
is a representation. At \(t=0\) it pushes densities forward, and its
adjoint on functions is composition with \(g\).

\subsection{Norm models and tails}\label{lattice-tails}

The following estimates also fix the signs in our choice of cocycle.
For each \(i\) let \(\mathfrak u_i\) be the sum of the positive root
spaces whose roots have positive coefficient of \(\alpha_i\). In the
exterior power of the adjoint representation of degree
\(\dim\mathfrak u_i\), take a unit generator \(v_i\) of the determinant
line of \(\mathfrak u_i\). Use the inner product induced by the Cartan
inner product on \(\mathfrak g\). The line is \(P\)-invariant, \(N\)
acts trivially on it, and its weight is
\[
  \chi_i=\sum_{\mathfrak g_\beta\subset\mathfrak u_i}m_\beta\beta
  =c_i\varpi_i,\qquad c_i>0 .
\]
All the other simple reflections preserve the summation set, and the
weight is positive in the open chamber. Write \(R_i\) for the
representation on the span of the orbit of \(v_i\). Its weights are
\(\chi_i\) minus nonnegative sums of positive roots, with highest
space the given line. Indeed, ordering the enveloping algebra with
negative root spaces first and positive ones last leaves only the
negative operators acting on the line, since the zero spaces preserve
it. Connectedness identifies the generated module with the orbit span.
By self-adjointness of \(A\) and orthogonality of \(K\),
\begin{align}
 \log\|R_i(g)\|&=c_i H_i(g),\nonumber\\
 \log\|R_i(g)R_i(k)v_i\|&=c_i\varpi_i(\sigma(g,kP)).
 \label{lattice-model}
\end{align}
The line map \(kP\mapsto[R_i(k)v_i]\) factors through \(X_j\) whenever
\(j\ne i\), since a representative of \(s_j\) preserves \(\mathfrak u_i\).
In particular \(b_{g,i}\) is constant on each such fiber.

It follows that \(D\) is subadditive. It is symmetric under inversion
by opposition and comparable to \(\|\kappa(g)\|\) since \(2\rho\)
is strictly positive on every nonzero vector in the closed chamber.
The cocycle law and \eqref{lattice-model} give
\[
 b_{g,i}(gy)=\varpi_i(\sigma(g,y))\le H_i(g),
 \qquad |b_g(x)|\ll D(g).
\]
The action, \(J_g\) and \(b_g\) have \(C^1\) bounds of the form
\(\exp(C(1+D(g)))\). To see this, decompose the Cartan part into
\(O(1+D(g))\) factors in a fixed compact set. Apply the chain rule,
additivity of \(b\) and \eqref{lattice-jac}. Throughout, \(\ll\)
allows a constant independent of the varying arguments, and
\(\asymp\) means bounds in both directions.

\begin{lemma}\label{lattice-loss}
If \(y\) has distribution \(m\), the nonnegative losses
\(H_i(g)-b_{g,i}(gy)\) have exponential tails uniformly in \(g\).
In particular,
\begin{equation}\label{lattice-diagonal}
                     \int_X J_g^2\,dm\asymp e^{D(g)} .
\end{equation}
\end{lemma}

\begin{proof}
For \(g=k\exp\kappa(g)l\) and \(y=k'P\), project the norm in
\eqref{lattice-model} onto the highest line before applying \(k\).
The loss multiplied by \(c_i\) is at most
\(-\log|\langle R_i(lk')v_i,v_i\rangle|\).
The matrix coefficient on the connected compact group \(K\) is real
analytic and equals one at the identity. Near each of its zeros a
directional derivative of some order \(d\ge1\) in local coordinates
is bounded away from zero. On an interval parallel to this direction,
a sublevel set of length \(L>0\) at level \(u\) contains \(d+1\)
points separated by \(c_d L\), by successive removal of short
intervals. Their divided difference has absolute value at most
\(C_d u/L^d\), and the mean value formula bounds it below by a
positive constant. Thus \(L\ll u^{1/d}\). Integration in the other
variables and a finite cover give a power bound for the sublevel
measure. Haar invariance removes \(l\). This proves the tail assertion.
Finally \(\int J_g^2\,dm=\int J_g(gy)\,dm(y)\). The integrand is at
most \(e^{D(g)}\) and is comparable to it where all the losses are
bounded by a sufficiently large constant, an event of probability
at least \(1/2\).
\end{proof}

\subsection{Spectral gaps in the panel stabilizers}

Write \(Y=\Gamma\backslash G\) with invariant probability \(dy\),
and normalize Haar measure \(dg\) on \(G\) so the quotient has volume
one. The right representation is \(U_a u(y)=u(ya)\).

\begin{lemma}\label{lattice-gap}
For each \(i\) there is a finite symmetric set \(C_i\subset P_i\) and
a constant \(\zeta_i>0\) such that
\[
    \max_{a\in C_i}\|U_a u-u\|_2\ge\zeta_i\|u\|_2
             \qquad (u\in L^2_0(Y)).
\]
\end{lemma}

\begin{proof}
We specify the ambient spectral result used here. On \(L^2_0(Y)\)
the restriction to every simple factor is isolated from the trivial
representation. This strong spectral gap for an irreducible lattice
in a connected semisimple group with finite center and no compact
factors is stated in \cite[\S1.1, discussion after Theorem 1.1]{lattice-beg}.
For the center-free nonuniform case see also
\cite[Theorem 1.12]{lattice-km}, with the two quotients identified
by inversion. For the passage from arithmetic congruence lattices
to arbitrary irreducible lattices in products see
\cite[pp.~284--285]{lattice-ks}. In the simple case here property
\((T)\) alone suffices, as there are no invariant vectors of mean
zero other than zero.

By \cite[Theorem 3.4]{lattice-km}, applied to this one unitary
representation, there is \(c>0\) such that on a dense subspace of
smooth vectors
\begin{equation}\label{lattice-mix}
           |\langle U_g u,u\rangle|\le C_u e^{-c\|\kappa(g)\|}.
\end{equation}
Indeed the distance in that estimate dominates a constant times
the symmetric space distance from \(K\) to \(gK\), which is comparable
to \(\|\kappa(g)\|\).

Here is the restriction argument. Choose a nonzero root vector for
\(\alpha_i\) and its negative Cartan involute. Their bracket belongs
to \(\mathfrak a\), by the involution, and is proportional to
\(\alpha_i^\vee\) by Killing duality. Normalizing gives an
\(\mathfrak{sl}_2\)-triple compatible with \(\vartheta\). Its action on
\(\mathfrak g\) is a sum of finite-dimensional \(\mathfrak{sl}_2\)-modules
of integral highest weights, each integrating to \(\mathrm{SL}_2(\mathbb R)\).
This gives a homomorphism into the adjoint group. The image lies in \(P_i\), the compact circle maps
into \(K\), and the positive diagonal subgroup maps into \(A\)
in the coroot direction.

Choose two hyperbolic matrices with disjoint fixed point pairs on
the projective line. For sufficiently high powers, the four letters
given by these powers and their inverses have disjoint small attracting
neighborhoods, each letter taking directions outside the neighborhood
of its inverse into its own and expanding vector lengths there by at
least two. Both properties follow in eigenvector coordinates by
compactness away from the repelling direction. A reduced word of
length \(l\) therefore expands some unit vector by at least \(2^l\),
starting outside the last inverse neighborhood. The image is free,
since the kernel is central. Singular value decomposition in
\(\mathrm{SL}_2(\mathbb R)\) gives \(\|\kappa(g)\|\gg l\) for its
image \(g\).

Let \(T\) be the average of the four \(U_a\) for the image letters
\(a\in C_i\). The length of a uniform random word after reduction
dominates a sum of independent signs with probability \(3/4\) of
being positive, by coupling the increments away from length zero
and increasing to one at zero. Consequently the probability of
length below \(n/4\) after \(n\) steps is exponentially small by
the exponential Markov inequality. Equation~\eqref{lattice-mix}
now gives
\[
   \|T^n u\|_2^2=\langle T^{2n}u,u\rangle
                     \le C'_u e^{-c'n}
\]
with \(c'>0\) independent of the smooth vector. By the spectral
theorem the spectral projection of the self-adjoint \(T\) onto
\(\{|\lambda|>e^{-c'/2}\}\) kills a dense subspace, hence vanishes.
Thus \(\|T\|<1\), giving the asserted inequality.
\end{proof}

\section{A discretization with a time variable}\label{lattice-reference}

\subsection{The first successful step}

Lattices in connected Lie groups are finitely generated
\cite[Corollary 1.6]{lattice-gs}. Fix a finite symmetric generating
set \(S_{\rm gen}\) containing \(e\) and \(S_*\). Choose a smooth,
compactly supported, \(K\)-bi-invariant probability density \(p\)
positive near \(S_{\rm gen}\). Set \(p_g(x)=p(g^{-1}x)\) and \(D_p=\operatorname{supp}p\).
Choose another such probability density \(\eta\), symmetric under
inversion and positive near \(D_p^{-1}D_p\) and \(e\). These densities
can be obtained by compact averaging smooth bumps positive near the
respective compact double saturations, with inversion averaging for
\(\eta\). For sufficiently small \(c>0\) put
\begin{align}
 H(x,y)&=\eta(x^{-1}y),\nonumber\\
 R(x,y)&=H(x,y)-c\sum_{g\in\Gamma}p_g(x)p_g(y)
                         \ \ge\ \tfrac12 H(x,y).
 \label{lattice-split}
\end{align}
Indeed the number of nonzero summands at \(x\) is at most
\(|\Gamma\cap D_p D_p^{-1}|\) since any two labels differ by such
an element. Where a summand is positive, \(x^{-1}y\in D_p^{-1}D_p\).

Starting with density \(p\), from \(x\) declare success with label
\(g\) with probability \(c p_g(x)\), then take the next position
with density \(p_g\). The remaining transition is the subprobability
kernel \(R\) and counts as a failure. Both kernels in
\eqref{lattice-split} are symmetric and invariant under simultaneous
left translation by \(\Gamma\). Write \(H,R\) also for their integral
operators.

\begin{lemma}\label{lattice-survival}
There are constants \(C<\infty\), \(0<\theta<1\) with
\[
          S_j:=\int_G R^j p\,dg\le C\theta^j .
\]
The first success law
\begin{equation}\label{lattice-first}
 \omega(j,g)=c\int_G (R^{j-1}p)(x)p_g(x)\,dx,\qquad j\ge1 ,
\end{equation}
is a probability, symmetric under \(g\mapsto g^{-1}\) for each \(j\).
Each time slice is finite, the first includes \(S_{\rm gen}\), and
\(D(g)\ll j+1\) on the \(j\)-th slice and on \(\operatorname{supp}R^jp\).
\end{lemma}

\begin{proof}
The periodization \(\bar p(\Gamma x)=\sum_g p_g(x)\) is bounded and
has integral one on \(Y\). Acting on functions on the quotient gives
\[
   \bar H u=\int_G\eta(a)U_a u\,da,\qquad
   \bar R u=\bar H u-c\langle u,\bar p\rangle\bar p .
\]
Indeed the integral of a lifted function against any \(p_g\) is its
quotient integral against \(\bar p\).

The form of \(I-\bar H\) is half the \(\eta\)-average of
\(\|U_a u-u\|_2^2\). It bounds a positive multiple of the squared
distance from constants. Otherwise take mean-zero unit vectors with
form tending to zero. For identity neighborhoods \(V,V'\) with
\(\eta\) bounded below on \(V\cup V'V\) and \(V\) of positive finite
volume, use
\[
       \|U_b u-u\|_2\le\|U_{ba}u-u\|_2+\|U_a u-u\|_2
\]
and integrate in \(a\in V\). The differences tend to zero uniformly
on \(b\in V'\), hence on every compact set by connectedness. This
contradicts Lemma~\ref{lattice-gap}. Adding
\(c|\langle u,\bar p\rangle|^2\) to the form thus bounds a positive
multiple of \(\|u\|_2^2\), since \(\int\bar p\,dy=1\).
The opposite spectral endpoint is controlled by
\[
   |\langle\bar R u,u\rangle|\le
                    \langle\bar R |u|,|u|\rangle .
\]
Consequently \(\|\bar R\|_{2\to2}\le\theta<1\). Symmetry and unfolding
give \(S_j=\langle\bar p,\bar R^j1\rangle\le\|\bar p\|_2\theta^j\).
This argument requires no lower bound for success at positions high
in a cusp.

The mass at time \(j\) is \(S_{j-1}-S_j\) with \(S_0=1\) for the
survival sequence. Symmetry of \(\omega(j,\cdot)\) follows from
self-adjointness of \(R\) and its commutation with left lattice
translations. The first slice includes \(S_{\rm gen}\) because \(p,p_g\) are
both positive near \(g\in S_{\rm gen}\). The positions after \(j\) failures lie
in \(D_p(\operatorname{supp}\eta)^j\), and labels at time \(j\)
in \(D_p(\operatorname{supp}\eta)^{j-1}D_p^{-1}\). This proves
finiteness and the length bounds by discreteness and subadditivity.
\end{proof}

\subsection{The twisted identity}

By left \(K\)-invariance the averages of \(\pi_t(x)1\) against \(\eta\)
and \(p\) are constant functions, with values denoted by \(\lambda(t)\)
and \(\psi(t)\), respectively. For example
\[
   \lambda(t)=\int_G\eta(g)\int_X
          J_g(x)e^{\,\mathrm i t\cdot b_g(x)}\,dm(x)\,dg .
\]
Both are characteristic functions, entire by compact support, with
value one at zero. For small real \(t\),
\begin{equation}\label{lattice-drift}
 \lambda(t)=1+\mathrm i v\cdot t+O(|t|^2),\quad v\ne0,\qquad
 1-\operatorname{Re}\lambda(t)\gg |t|^2 .
\end{equation}
Indeed \(v\) is the mean of \(b_g(x)\) for the indicated probability.
The scalar \(2\sum Q_i v_i\) is the \(\eta\)-average of
\(\int J_g\log J_g\,dm\). These integrals are nonnegative by convexity,
and strictly positive on an open set of positive \(\eta\)-mass.
For \(g=\exp H\) near \(e\), \(b_{g,i}(P)=\varpi_i(H)\), so \(J_g(P)\)
can differ from one, and every nonzero real linear combination of the
\(b_{g,i}\) is nonzero on an open set of positive mass. Thus the
second moment matrix is positive definite, proving \eqref{lattice-drift}.

Define the slice operator and the surviving boundary vector by
\[
 T_j(t)=\sum_g\omega(j,g)\pi_t(g),\qquad
 V_j(t)=\int_G(R^jp)(x)\pi_t(x)1\,dx .
\]
In particular \(V_0(t)=\psi(t)1\). At the first transition after
\(j-1\) failures, the complete kernel \(H\) multiplies the current
vector by \(\lambda(t)\), while the success term contributes
\(\psi(t)T_j(t)1\). This follows by writing the new position as
\(xa\) for \(H\) or as \(ga\) for a success labeled \(g\), then
using the representation law. Hence
\begin{align}
 V_j(t)&=\lambda(t)V_{j-1}(t)-\psi(t)T_j(t)1,\nonumber\\
 0\le V_j(0)&=1-\sum_{k=1}^jT_k(0)1\le1,\qquad
      \int_X V_j(0)\,dm=S_j .
 \label{lattice-pointwise}
\end{align}
The inequalities hold at every point.

\begin{proposition}\label{lattice-identity}
For some \(s_0\in(0,1)\) and \(\delta>0\), the series
\begin{align*}
 T^\omega(z,t)&=\sum_{j\ge1}z^j T_j(t),\\
 B(z,t)&=\psi(t)^{-1}\sum_{j\ge0}z^j V_j(t)
\end{align*}
are bounded and holomorphic on a neighborhood of the closed polydisk
\(\mathcal D=\{|z|\le1+\delta,\ |t|_\infty\le\delta\}\)
as operators and vectors, respectively, on \(H^s\) for \(0\le s\le s_0\).
They satisfy
\begin{equation}\label{lattice-refeq}
 (I-T^\omega(z,t))1=(1-z\lambda(t))B(z,t),
 \qquad B(1,0)\ge1\quad m\text{-almost everywhere}.
\end{equation}
For a finite law \(\mu(j,g)\) define
\(T^\mu(z,t)=\sum_{j,g}z^j\mu(j,g)\pi_t(g)\).
The normalized truncations
\[
      \mu^{[L]}(j,g)=\frac{\mathbf 1_{\{j\le L\}}\omega(j,g)}{1-S_L}
\]
satisfy \(T^{\mu^{[L]}}\to T^\omega\) exponentially fast in operator
norm on these spaces uniformly on \(\mathcal D\).
\end{proposition}

\begin{proof}
By \eqref{lattice-pointwise}, \(T_j(0)\) has \(L^\infty\) norm at
most one and its \(L^1\) norm equals the slice mass. Moreover
\(\|V_j(0)\|_2\le S_j^{1/2}\). For complex \(t\) the corresponding
absolute values increase by a factor of at most
\(\exp(C(j+1)|\operatorname{Im}t|)\) by the length bound. Interpolating
the operator norms between \(L^1\) and \(L^\infty\) gives exponential
decay on \(L^2\) for \(t\) sufficiently small, also valid for the
vectors. On \(H^1\) the bounds are \(\exp(C'(j+1))\), by the \(C^1\)
estimates, the bound on the Jacobian in change of variables and the
mass bounds. Interpolation with \(L^2\) gives exponential decay up
to some \(s_0>0\). Each slice is entire as a function of \(t\) in
these norms by compact support. Choose \(\delta\) small enough to
preserve summability on a larger polydisk with \(\psi\) nonvanishing.
This proves the analyticity and the truncation assertion, since
\(S_L\) decays exponentially. Summing the recursion proves the identity.
For the inequality the term \(j=0\) equals one, and the other terms
are nonnegative at \((1,0)\).
\end{proof}

\section{Correction on proper flags}\label{lattice-marginals}

\subsection{Contraction on one marginal}

Write \(\omega_1(g)=\sum_j\omega(j,g)\). By \eqref{lattice-refeq},
\(m\) is \(\omega_1\)-stationary, hence so is \(m_i\) on \(X_i\).
Define
\[
 T^{(i)}h(x)=\sum_g\omega_1(g)J_g^{(i)}(x)h(g^{-1}x),\qquad
 J_g^{(i)}=\frac{dg_*m_i}{dm_i}.
\]
For later use, the identity \(T^{(i)}1=1\) almost everywhere implies
the pointwise bound
\begin{equation}\label{lattice-base}
        \sum_g\omega_1(g)J_g^{(i)}(x)\le1
                       \qquad\text{for every }x\in X_i .
\end{equation}
Each finite subsum is continuous and bounded by one almost everywhere,
and \(m_i\) has full support.

\begin{proposition}\label{lattice-margap}
For each \(i\), \(\|T^{(i)}\|_{L^2_0(m_i)\to L^2_0(m_i)}<1\).
\end{proposition}

\begin{proof}
The operator preserves integrals and is a contraction by Jensen's
inequality. Suppose mean-zero unit vectors \(h_n\) have
\(\|T^{(i)}h_n\|_2\to1\). The integral of the variance of
\(h_n(g^{-1}x)\) under the probabilities
\(\omega_1(g)J_g^{(i)}(x)\) equals \(1-\|T^{(i)}h_n\|_2^2\).
The weights of \(e\) and of each member of \(S_{\rm gen}\) have strictly positive
lower bounds by compactness and Lemma~\ref{lattice-survival}. Keeping
the identity-generator pairs in the variance and then composing fixed
words yields
\begin{equation}\label{lattice-approxinv}
        \|h_n\circ\gamma^{-1}-h_n\|_2\longrightarrow0
                         \qquad(\gamma\in\Gamma),
\end{equation}
since each fixed composition is bounded on \(L^2(m_i)\).

\paragraph{Distribution of the squared norms.}
For a weak limit \(\nu\) of a subsequence of \(|h_n|^2m_i\),
\eqref{lattice-approxinv} gives
\(\gamma_*\nu=J_\gamma^{(i)}\nu\). Indeed the difference of squared
absolute values tends to zero in \(L^1\), and the fixed Jacobian is
bounded and continuous. By \eqref{lattice-base},
\[
    \sum_g\omega_1(g)g_*\nu
     =\left(\sum_g\omega_1(g)J_g^{(i)}\right)\nu\le\nu .
\]
Equality follows from the masses. Uniqueness on the quotient flag
therefore gives \(\nu=m_i\). This argument applies even if the
initial weak limit is singular. Thus \(|h_n|^2m_i\) tends
weakly~to~\(m_i\).

Also \(h_n\rightharpoonup0\) in \(L^2(m_i)\). By
\eqref{lattice-approxinv} each weak limit is \(\Gamma\)-invariant.
Its bounded truncations, pulled back by \(g\mapsto gP_i\), descend
to \(Y\) and are fixed by each \(U_a\), \(a\in C_i\). They are
constant by Lemma~\ref{lattice-gap}. Since the map onto \(X_i\) is
a smooth surjective submersion, the limit is constant, hence zero
by its mean.

\paragraph{Localization on the lattice quotient.}
Set \(u_n(g)=h_n(gP_i)\). These functions are right \(P_i\)-invariant,
locally bounded in \(L^2(G)\) uniformly in \(n\), and asymptotically
left \(\Gamma\)-invariant in \(L^2\) on every compact set by
\eqref{lattice-approxinv}. For compactly supported continuous \(\phi\),
\begin{equation}\label{lattice-local}
    \int_G\phi |u_n|^2\,dg\longrightarrow\int_G\phi\,dg,
    \qquad \int_G\phi u_n\,dg\longrightarrow0 .
\end{equation}
All these conclusions follow by pushing a compactly supported
continuous density to \(X_i\), where it has continuous density by
submersion coordinates and a partition of unity. Regular approximation
and Cauchy--Schwarz extend \eqref{lattice-local} to indicators of
relatively compact Borel sets with null boundary.

Fix \(\varepsilon>0\). Take a relatively compact \(D_0\subset Y\)
of measure greater than \(1-\varepsilon\) with null boundary,
and a Borel section \(s:D_0\to G\) with relatively compact image
of null boundary. To do so cover a compact set of the desired
measure by finitely many precompact coordinate balls evenly covered
over their closures and with null boundaries. Take successive differences
and a local section on each piece. Define \(u_n^\circ(y)=u_n(s(y))\)
on \(D_0\) and zero elsewhere. Then
\[
 \|u_n^\circ\|_2^2\longrightarrow |D_0|,\qquad
             \int_Yu_n^\circ\,dy\longrightarrow0
\]
by \eqref{lattice-local}. For \(a\in C_i\), on \(D_0\cap D_0a^{-1}\)
one has \(s(ya)=\gamma s(y)a\) with \(\gamma\) ranging over a fixed
finite set by relative compactness. The integrated squared difference
between \(u_n^\circ(ya)\) and \(u_n^\circ(y)\) there tends to zero,
by right invariance and the finite sum of local left translation errors.
The two crossing regions each contribute at most \(\varepsilon\)
in the limit. Indeed on \(D_0\setminus D_0a^{-1}\) the integral
is that of \(|u_n^\circ|^2\), converging to the measure of this
region by \eqref{lattice-local} on the sections, since its boundary
is null. Change variables by \(a\) for the other crossing.
The set \(C_i\) is finite, so these estimates hold simultaneously.
Subtracting the mean and applying Lemma~\ref{lattice-gap} gives
\(\zeta_i^2(1-\varepsilon)\le2\varepsilon\), impossible for
arbitrarily small \(\varepsilon\).
\end{proof}

\subsection{Decomposing a sum of marginal spaces}

The conditional expectations \(E_i\) need not commute. We use the
chambers determined by a pair of opposite flags to decompose their
joint range.

\begin{lemma}\label{lattice-weyl}
Write \(W\) for the restricted Weyl group. Each \(h\in\mathcal W\)
has a decomposition \(h=\sum_i h_i\) with \(h_i\) lifted from
\(L^2_0(X_i,m_i)\) and
\[
                  \sum_i\|h_i\|_2\le (|W|-1)\|h\|_2 .
\]
\end{lemma}

\begin{proof}
For independent \(m\)-distributed \(x,y\), almost surely
\((x,y)=(gP,g\dot w_0P)\) where \(w_0\) is the longest element
and dots denote representatives in \(K\). Indeed the other Bruhat
orbits have lower dimension. Put \(P^-=\dot w_0P\dot w_0^{-1}\).
The ambiguity in \(g\) is right multiplication by
\(P\cap P^-=MA\), which fixes every \(\dot wP\). Thus
\(z_w(x,y)=g\dot wP\) is well defined and smooth on the open orbit.
Its law is \(m\) by diagonal \(K\)-equivariance. Consequently
\[
           L_w h(x)=\int_X h(z_w(x,y))\,dm(y)
\]
preserves integrals and is a contraction on \(L^2\). Also \(L_e=I\).

For \(w\ne e\) fix a left descent \(i\), so \(w^{-1}\alpha_i<0\).
When \(gP_i\) and \(g\dot w_0P\) are held fixed, \(g\) can change
by right multiplication precisely by
\[
   P_i\cap P^-=MA\exp(\mathfrak g_{-\alpha_i}
                                      \oplus\mathfrak g_{-2\alpha_i}).
\]
This follows from the Levi decomposition of \(P_i\), whose negative
root spaces are just those displayed. The intersection fixes
\(\dot wP\) by the descent condition. Thus \(z_w\) factors through
the corresponding open orbit in \(X_i\times X\), so \(L_w h\) is
lifted from \(X_i\).

The alternating operator \(R_W=\sum_w\det(w)L_w\) kills every lift
from \(X_i\). Pair \(w\) with \(ws_i\), as the two resulting flags
have the same image in \(X_i\). Therefore \(R_W=0\) on the closed
span \(\mathcal C^\perp\) of the marginal spaces. On this span,
\(h=(I-R_W)h=-\sum_{w\ne e}\det(w)L_wh\). Grouping terms by their
chosen descents and using mean preservation gives the lemma.
\end{proof}

\begin{corollary}\label{lattice-inverse}
There exists \(s\in(0,s_0]\) such that the compression
\(Q(I-T^\omega(1,0))\) on \(\mathcal W\cap H^s\) has a bounded inverse
on that space.
\end{corollary}

\begin{proof}
Write \(T=T^\omega(1,0)\). On a lift from \(X_i\), \(T^*\) acts
as the lift of \((T^{(i)})^*\), since adjoints average composition
with the group elements. These operators preserve mean-zero functions
by stationarity. Lemma~\ref{lattice-weyl} and
Proposition~\ref{lattice-margap} give
\[
 \|(T^*)^n h\|_2\le (|W|-1)\theta_1^n\|h\|_2,\qquad
 h\in\mathcal W,\quad
 \theta_1=\max_i\|T^{(i)}|_{L^2_0}\|<1 .
\]
As \(T^*\) preserves \(\mathcal W\), this bounds powers of \(QTQ\)
on \(L^2\) by taking adjoints. Choose a fixed power of norm less
than one. It is bounded on \(H^{s_0}\) by
Proposition~\ref{lattice-identity} and the commutation of \(Q\)
with the Sobolev scale. Interpolation gives strict contraction of
that power on \(H^s\) for sufficiently small positive \(s\). Summing
the Neumann series on \(\mathcal W\cap H^s\) proves the assertion.
\end{proof}

\section{Geometry of flag translates}\label{lattice-geometry}

This section and Section~\ref{lattice-translates} use only discreteness
of \(\Gamma\). We first count how many group elements can have given
Cartan coordinates and given losses at one flag. We then describe the
variation of those losses on a single rank-one fiber.

\subsection{Counting at one flag}

Put
\[
  n_j(g)=\lceil H_j(g)\rceil,\qquad
  \delta_j(g,x)=n_j(g)-b_{g,j}(x)\ge0 ,
\]
and write \(n(g)=(n_1(g),\ldots,n_r(g))\).

\begin{lemma}\label{lattice-count}
For \(n\in\mathbb Z^r,\ k\in\mathbb Z_{\ge0}^r\) and \(x\in X\),
the number of \(g\in\Gamma\) with \(n(g)=n\) and
\(k_j\le\delta_j(g,x)<k_j+1\) for all \(j\) is at most
\begin{equation}\label{lattice-box}
                  C\exp\left(2\sum_j Q_j k_j-\beta\sum_j k_j\right)
\end{equation}
for some \(\beta>0\). Enlarging all intervals by a bounded amount
only changes the constant.
\end{lemma}

\begin{proof}
Thicken the elements on the right by a common relatively compact
identity neighborhood with disjoint lattice translates. The
\(H_j\) change by \(O(1)\) by \eqref{lattice-model} applied to the
right multiplier and its inverse. The \(b_{g,j}(x)\) change by
\(O(1)\) by the cocycle law. The Cartan integration formula on
\(G\) has radial factor proportional to
\(\prod_{\alpha>0}\sinh(\alpha(H))^{m_\alpha}\) on the closed
chamber. For clarity, in the map \((k,H,l)\mapsto k\exp H\,l\),
one may remove the simultaneous \(M\) ambiguity in \(k,l\).
After left trivialization the two compact variations for
\(X_\alpha+\vartheta X_\alpha\), \(X_\alpha\in\mathfrak g_\alpha\),
give the columns
\[
  (e^{-\alpha(H)},e^{\alpha(H)})^{\mathsf T},
  \qquad (1,1)^{\mathsf T}
\]
in the \(X_\alpha,\vartheta X_\alpha\) coordinates. The centralizer
and radial variations give constant factors. This yields the formula
on the regular chamber, the walls contributing Haar measure zero.
Hence on the enlarged box in \(H\) the radial integral is
\(O(\exp(2\sum_jQ_j n_j))\), since the \(\varpi_j\) are a basis.

For fixed \(H,l\), averaging in the left compact factor amounts to
testing the losses for \(g_0=\exp H\,l\) at the uniform flag \(k^{-1}x\).
Under \(J_{g_0}dm\) the enlarged loss event has probability
\(O(e^{-\beta\sum_j k_j})\) by Lemma~\ref{lattice-loss}, using a
coordinate with maximal \(k_j\) and reducing \(\beta\). On this event
\(J_{g_0}\asymp\exp(2\sum_j Q_j(n_j-k_j))\) by \eqref{lattice-jac}.
Divide by this factor to estimate its \(m\)-probability. Multiplication
by the radial bound and division by the volume of the thickening give
\eqref{lattice-box}.
\end{proof}

\subsection{A horizontal metric on the fibers}

Fix \(i\) and use the abbreviations
\[
 V=\mathfrak g_{-\alpha_i},\qquad Z=\mathfrak g_{-2\alpha_i},
 \qquad Q_i=\dim V+2\dim Z .
\]
The horizontal tangent space at \(P\) in \(P_i/P\) is \(V\), with
its Cartan inner product. Transport this space and metric by
\(K\cap P_i\), then to every fiber by \(K\). This is well defined
since the isotropy \(M\) preserves them. For \(g^{-1}\) acting from
one fiber to another the horizontal length multiplier \(L(x)\) and
the Jacobian for conditional probabilities are
\begin{equation}\label{lattice-fiberjac}
 L(x)=\exp(\alpha_i(B_g(x))),\qquad
       \operatorname{Jac}_{\rm fib}(g^{-1})(x)=L(x)^{Q_i}.
\end{equation}
Indeed in compact frames the derivative is parabolic. Positive
unipotents act trivially on \(V\) modulo \(\mathfrak p\) by simplicity
of the root, and on the quotient of the fiber tangent by \(V\) they
also act trivially. The two split weights are \(-\alpha_i,-2\alpha_i\), and
the compact part acts orthogonally. In particular \(J_g/L^{Q_i}\)
is constant on each fiber. In its logarithm the coefficient of
\(b_{g,i}\) cancels since \(\mathsf A_{ii}=2\), and all other
coordinates are constant there.

Write \(d_i\) for the infimum of lengths of piecewise smooth
horizontal paths and \(\nabla_i\) for the horizontal gradient.
On the rank-one flag the open cell
\(\exp(V\oplus Z)P\) omits just one point by Bruhat decomposition.
In exponential coordinates the group law and dilations are
\begin{align*}
 (u,z)(u',z')&=(u+u',z+z'+[u,u']/2),\\
 \Delta_\lambda(u,z)&=(\lambda u,\lambda^2 z).
\end{align*}
The bracket spans \(Z\). In fact for \(X_0\ne0\) in \(V\) take a root
triple \(X_0,Y_0,H_0\) with \(H_0=-\alpha_i^\vee\) as in the proof
of Lemma~\ref{lattice-gap}. For \(z\in Z\), \([X_0,z]=0\), so
\[
           [X_0,[Y_0,z]]=[H_0,z]=4z,\qquad [Y_0,z]\in V .
\]
When \(Z=0\) the horizontal metric is Riemannian.

In this chart the distribution is the left translate of \(V\)
by \eqref{lattice-fiberjac}, with metric comparable on compact
subsets to the left-invariant horizontal metric. Near the origin
the distance from the origin is comparable to
\(R(u,z)=|u|+|z|^{1/2}\). The lower bound follows by integrating
\(\dot z=[u,\dot u]/2\) along horizontal paths, since paths
leaving a fixed chart cost a positive length. For the upper bound
follow a straight horizontal segment, then realize the central
component by commutator rectangles using a fixed basis of brackets.
A rectangle with sides \(sX,tY\) produces \(st[X,Y]\), so the total
length for that component is \(O(|z|^{1/2})\). These paths show
that \(d_i\) induces the usual topology. The fibers are connected
by the dense connected open cell, so the distance is finite and
the diameter bounded. The conditional probability \(m_\xi\) on
the fiber over \(\xi\in X_i\) has smooth positive density.
Compact transitivity and the above coordinates give
\begin{equation}\label{lattice-volume}
              m_\xi(B_i(x,a))\asymp a^{Q_i},\qquad 0<a\le1 ,
\end{equation}
where \(B_i(x,a)\) is the \(d_i\)-ball.

\begin{lemma}\label{lattice-poincare}
Uniformly on fibers, for fixed \(C_0>0\) and \(0<a\le1\),
\begin{align}
 &a^{-Q_i}\iint_{d_i(x,y)\le C_0a}|\phi(x)-\phi(y)|^2
                                  \,dm_\xi(y)\,dm_\xi(x)
       \nonumber\\
 &\hspace{20mm}\ll a^2\big(\|\nabla_i\phi\|_2^2+\|\phi\|_2^2\big).
 \label{lattice-difference}
\end{align}
Here the norms are on the fiber. The estimate also holds integrated
over \(X_i\).
\end{lemma}

\begin{proof}
For \(a\) bounded below the norm term suffices. For small \(a\)
cover the fiber by finitely many smaller precompact open subsets
of big-cell charts. In each chart write \(y=xh\). Then \(R(h)\ll a\)
by the local distance bound and left invariance up to bounded
factors. For fixed \(h\), join the identity to \(h\) by the path
just constructed of length \(O(a)\) and left translate by \(x\).
All such paths stay in a fixed larger compact part of the chart
for small \(a\). Cauchy--Schwarz along the path and integration
in \(x\) give a bound \(Ca^2\|\nabla_i\phi\|_2^2\) for the integral
of the squared difference for fixed \(h\). Indeed right translation
by each point of the path preserves Lebesgue measure by the group
law, and the smooth densities are comparable to Lebesgue measure
there. Integration in \(h\) costs \(O(a^{Q_i})\). This proves
\eqref{lattice-difference} for smooth inputs, and passage to the
closure in the indicated norm and integration over the base give
the stated versions.
\end{proof}

\subsection{The profile of the fiber Jacobian}

\begin{lemma}\label{lattice-profile}
On every fiber choose a point \(\theta\) maximizing \(\log L\) and
denote the maximum by \(m_*\). One can choose the point so that
\(m_*\ge0\) and uniformly in \(g\) and the fiber,
\begin{align}
 \tfrac12(m_*-\log L(x))
      &=\log(1+e^{m_*}d_i(x,\theta))+O(1),\nonumber\\
               |\nabla_i\log L|&\ll e^{m_*}.
 \label{lattice-profileeq}
\end{align}
\end{lemma}

\begin{proof}
Between compact frames \(g^{-1}\) acts by an element of \(P_i\).
The unipotent radical of \(P_i\) acts trivially on \(P_i/P\) by
normality and containment in \(P\). The central split torus of the
Levi, in \(\ker\alpha_i\), also acts trivially. The rank-one Cartan
decomposition in the Levi therefore reduces the map, up to compact
isometries on the two sides, to
\[
                 a_t=\exp(-t\alpha_i^\vee/2),\qquad t\ge0 .
\]
The sign can be chosen using \(s_i\). On the open cell this is
\(\Delta_{e^t}\). Its horizontal multiplier at \(P\) equals \(e^t\),
and this is its maximum. To see the upper bound, apply the norm
model \eqref{lattice-model} in the rank-one semisimple Levi to
\(a_t^{-1}\) at the image point. The simple root there is a positive
multiple of the unique fundamental weight and has value \(t\)
on the Cartan projection of \(a_t^{-1}\). The cocycle relation in
\eqref{lattice-fiberjac} thus bounds the log multiplier by \(t\).

Write \(F(w)\,dw\) for the compact-invariant probability in the open
cell, \(w=(u,z)\). We claim
\[
                 F(w)\asymp (1+R(w))^{-2Q_i}.
\]
For \(R(w)\le1\) use smooth positivity. Otherwise write
\(w=\Delta_R v\) with \(R=R(w)\), \(R(v)=1\). This unit sphere is
compact in the opposite open cell as well, where \(a_{\log R}\)
acts by \(\Delta_{1/R}\). The Jacobian for the smooth probability
there at \(v\) is comparable to \(R^{-Q_i}\), since both the starting
points and all their contracted images lie in a compact subset of
that cell. In the original chart the same Jacobian is
\(R^{Q_i}F(\Delta_Rv)/F(v)\), proving the claim. Consequently
\[
     L(w)^{Q_i}=e^{Q_it}\frac{F(\Delta_{e^t} w)}{F(w)}
       \asymp e^{Q_it}(1+e^t d_i(w,P))^{-2Q_i}.
\]
Here \(d_i(w,P)\asymp\min(1,R(w))\) by compactness and the local
distance estimate. Continuity includes the omitted point.
For the derivative, write \(a_t\) as a product of unit times and
a remaining bounded time. Differentiate the sum of the log
multipliers. Each bounded-time term has bounded horizontal gradient,
and the preceding time \(s\) costs at most \(e^s\) by the maximum
bound. Summing the geometric series proves \eqref{lattice-profileeq}.

The center can be chosen measurably in the base. For example,
in local compact frames the maxima are continuous in the parameter.
The choices of Cartan factors for the fixed value \(t=m_*\) form
nonempty closed subsets of a compact metric space with closed graph.
A Borel choice follows by successively intersecting with the first
closed ball meeting the remaining set in finite covers of radii
tending to zero. At every finite stage the intersection tests are
Borel by compactness. Transporting \(P\) back by the first acting
compact factor gives the required center.
\end{proof}

\section{Weighted estimates for translates}\label{lattice-translates}

For a finitely supported complex array \(a\) on \(\Gamma\) write
\[
 A_t(a)=\sum_g a(g)\pi_t(g),\qquad
 \mathcal N(a)^2=\sum_g |a(g)|^2e^{D(g)} .
\]
Here and below Fourier variables in integrals are real.

\begin{proposition}\label{lattice-translate}
For \(0<s\le1\) and \(q\in\mathcal C\cap H^s\),
\begin{equation}\label{lattice-centered}
                 \|A_0(a)q\|_2\ll_s\mathcal N(a)\|q\|_{H^s}.
\end{equation}
For every \(q\in L^2\),
\begin{equation}\label{lattice-twist}
     \int_{[-1,1]^r}\|A_t(a)q\|_2^2\,dt
                       \ll\mathcal N(a)^2\|q\|_2^2 .
\end{equation}
Suppose \(r\ge4\), \(U=[-h,h]^r\) with \(0<h\le1\), and \(d\) is
measurable on \(U\) with \(|d(t)|\ge c|t|^2\) and
\(\int_U|d(t)|^{-2}\,dt\le C_0\). Then for \(q\in\mathcal C\cap H^s\),
\begin{equation}\label{lattice-singular}
    \int_U\frac{\|A_t(a)q\|_2^2}{|d(t)|^2}\,dt
          \ll_{s,c,C_0}\mathcal N(a)^2\|q\|_{H^s}^2 .
\end{equation}
\end{proposition}

The first estimate sums Cartan scales using cancellation on fibers.
The second uses Fourier orthogonality in place of cancellation. The
third requires both, with the choice of estimate made separately for
each coordinate.

\subsection{One Cartan box}

Let \(S\subset\{1,\ldots,r\}\) index coordinates in which we will
use cancellation, and \(I\) denote its complement. Allow factors
\(u_{g,j}\), \(j\in I\), depending on \(x\) only through \(b_{g,j}(x)\),
and satisfying
\[
              |u_{g,j}|\le C(1+\delta_j(g,x))^p
\]
for some fixed \(p\ge0\). Estimates are uniform in auxiliary
parameters satisfying these bounds. For finite coefficients \(c_g\)
set
\begin{align*}
 W[g]q(x)&=e^{-D(g)/2}J_g(x)q(g^{-1}x)\prod_{j\in I}u_{g,j}(x),\\
 W_nq&=\sum_{g:n(g)=n}c_g W[g] q,\qquad
 C_n^2=\sum_{g:n(g)=n}|c_g|^2 .
\end{align*}
Here \(W[g]\) denotes a single term and \(W_n\) the sum indexed by an
integer vector. In the ordinary box \(k_j\le\delta_j<k_j+1\) put
\(K_0=\sum_j k_j\), \(K_1=\sum_jQ_j k_j\). On this set the norm of
a single term without its coefficient is bounded by
\[
                  C(1+K_0)^{rp} e^{-K_1}\|q\|_2 .
\]
Indeed \(e^{-D(g)}J_g\ll e^{-2K_1}\) there, while the other factor
\(J_g\) in the squared norm permits change of variables \(x=gy\).
Pointwise Cauchy--Schwarz with the overlap bound
\eqref{lattice-box}, followed by integration, gives the same bound
for the sum on these boxes multiplied by
\(C_n\exp(K_1-\beta K_0/2)\). Summing in \(k\) yields
\begin{equation}\label{lattice-single}
                        \|W_nq\|_2\ll C_n\|q\|_2 .
\end{equation}

\subsection{Localization along one fiber}

Fix \(i\in S\), let \(s_i(n)=(\mathsf A n)_i\), and for each \(g\)
and each fiber put \(\delta_i^*=\min_{\rm fib}\delta_i(g,\cdot)\).
The other deficits are constant along that fiber. With \(m_*\)
as in Lemma~\ref{lattice-profile}, \eqref{lattice-fiberjac} gives
\begin{align}
 m_*&=s_i(n)-2\delta_i^*-\sum_{j\ne i}\mathsf A_{ij}\delta_j,\nonumber\\
 \delta_i-\delta_i^*&=\tfrac12(m_*-\log L).
 \label{lattice-scales}
\end{align}
We now use a different partition. Take
\(k_i=\lfloor\delta_i^*\rfloor\) and \(k_j=\lfloor\delta_j\rfloor\)
for \(j\ne i\). They depend on \(g\) and the base point only. Write
\(W_{n,k}q\) for the sum in which each term is restricted to its
corresponding set. With \(K_0,K_1\) defined as above put
\[
  M=\max(0,s_i(n)-(\mathsf A k)_i),\quad
  \Lambda_k=e^{2K_1-\beta K_0},\quad
  D_k=(1+K_0)^{rp}e^{-\beta K_0/2}.
\]
Then \(m_*=M+O(1)\). In the rest of this subsection \(M\) denotes
this real parameter.

For the chosen \(n,k\), on any fixed fiber at most \(C\Lambda_k\)
centers \(\theta_g\) can lie in a ball of radius \(C'e^{-M}\).
Indeed at the center of the ball the deficits for all those \(g\)
satisfy the enlarged ordinary box bounds by \eqref{lattice-profileeq}
and \eqref{lattice-scales}. Use Lemma~\ref{lattice-count} there.
Covering larger balls by such small ones gives, for \(b\ge e^{-M}\),
\begin{equation}\label{lattice-overlap}
    \#\{g\text{ in these sets}:d_i(x,\theta_g)\le C'b\}
                    \ll\Lambda_k(b e^M)^{Q_i}.
\end{equation}
A maximal separated subset supplies the cover, with cardinality
bounded by disjoint half-radius balls and \eqref{lattice-volume}.
The bound remains valid for \(b\ge1\) by compactness.

Subdivide each term by \(u=\lfloor\delta_i-\delta_i^*\rfloor\).
It is then supported along the fiber in a ball of radius \(C b\)
about \(\theta_g\), with \(b=e^{u-M}\), by
\eqref{lattice-profileeq}. Its \(L^2(X)\) norm without its coefficient
is bounded by
\begin{equation}\label{lattice-atom}
                C(1+K_0)^{rp}e^{-K_1-Q_i u}\|q\|_2 .
\end{equation}
The change of variables is the same as for \eqref{lattice-single},
and no multiplier uses the \(i\)-th coordinate. The square root of
the overlap in \eqref{lattice-overlap} leaves the summable factor
\(D_ke^{-Q_i u/2}\). Thus
\begin{align}
 \|W_{n,k}q\|_2&\ll C_nD_k\|q\|_2,\nonumber\\
 \|\nabla_iW_{n,k}q\|_2&\ll C_nD_k e^M\|q\|_{H^1}.
 \label{lattice-low}
\end{align}
For the derivative first differentiate on the fiber before partitioning
in \(u\). The restriction defining \(k\) and all multipliers are
fiber-constant. The gradient of \(\log J_g\) along the fiber costs
\(O(e^M)\) by \eqref{lattice-fiberjac} and \eqref{lattice-profileeq}.
The derivative of the composed input is bounded by \(Ce^M\) times
the horizontal gradient at \(g^{-1}x\). Apply the preceding norm and
overlap calculation to these differentiated terms. The \(L^2\) norm
of the input horizontal gradient is bounded by \(C\|q\|_{H^1}\).
This proves the estimate first for smooth inputs and then by density
in the integrated fiber gradient norm.

\subsection{Pairing two Cartan boxes}

Take a second pair \(n',k'\) with parameter \(M'\le M\). Suppose
\(E_iq=0\). Each individual term of \(W_{n,k}q\) has zero integral
on almost every fiber. Indeed \(J_g/L^{Q_i}\), the multipliers and
the restriction defining \(k\) are fiber-constant, and \(L^{Q_i}\)
changes variables to the image fiber. The exceptional set of image
fibers has null preimage since the base action is smooth and
nonsingular.

Set \(\phi=W_{n',k'}q'\), initially with \(q'\in H^1\), and
\[
              a_0=e^{-(M+M')/2},\qquad e^{-M}\le a_0\le1 .
\]
In the pairing with the \(g\)-term, subtract from \(\phi\) its average
\(\phi_g\) on \(B_i(\theta_g,a_0)\) on each fiber. Do this before
subdividing by \(u\), so that every annulus of that term uses the
same average. Denote by \(\Omega_{g,u}\subset X\) the set with the
prescribed \(k,u\) for \(g\). We claim, for \(b=e^{u-M}\), that
\begin{align}
 &\sum_{g:n(g)=n}\int_{\Omega_{g,u}}|\phi-\phi_g|^2\,dm
     \nonumber\\[-2pt]
 &\qquad\ll \Lambda_k e^{Q_i u}
 \begin{cases}
 a_0^2\big(\|\phi\|_2^2+\|\nabla_i\phi\|_2^2\big),& b\le a_0,\\
 \|\phi\|_2^2,& b>a_0 .
 \end{cases}\label{lattice-test}
\end{align}
If \(b\le a_0\), use Jensen in the averaging point \(y\).
Then \(d_i(x,y)\le C'a_0\). The overlap at \(x\) is bounded by
\(C\Lambda_k e^{Q_i u}\) by \eqref{lattice-overlap}, and
\eqref{lattice-difference} absorbs the average normalization.
If \(b>a_0\), the term containing \(|\phi(x)|^2\) uses the same
overlap. For the averaged term, integration in \(x\) costs
\(O(b^{Q_i})\), Jensen costs \(O(a_0^{-Q_i})\), and overlap at
\(y\) costs \(O(\Lambda_k(a_0e^M)^{Q_i})\). Their product gives the
claimed bound, also after integration over the base.

For each \(u\), Cauchy--Schwarz in the sum of the individual
\(L^2\) spaces uses \eqref{lattice-atom} for the coefficient-weighted
terms and \eqref{lattice-test} for the test functions. If \(b\le a_0\)
we gain \(a_0 e^{M'}=e^{-(M-M')/2}\) by \eqref{lattice-low}. If
\(b>a_0\), sum \(e^{-Q_i u/2}\) over \(u>(M-M')/2\), using \(Q_i\ge1\).
Consequently
\begin{align}
 |\langle W_{n,k}q,W_{n',k'}q'\rangle|
     &\ll C_n C_{n'}D_kD_{k'}e^{-(M-M')/4}
        \|q\|_2\|q'\|_{H^1} .\label{lattice-pair}
\end{align}
For \(L^2\) input on the second side, \eqref{lattice-low} gives
the same bound without the exponential gain. Interpolating the
functional of \(q'\) replaces the Sobolev order by \(s\) and the
exponent \(1/4\) by \(s/4\). If \(M<M'\), exchange sides, now assuming
\(E_iq'=0\) as well.

Since \(s_i(n)=\alpha_i(\kappa(g))+O(1)\ge-O(1)\) on a nonempty
Cartan box, \(|M-s_i(n)|\le C(1+K_0)\). The analogous bound holds
on the other side. Reducing the exponent to some
\(0<c_s\le s/4\) with \(C c_s<\beta/4\), we can absorb these two
changes of parameters into \(D_kD_{k'}\) and still sum both vectors
of indices. We have proved
\begin{align}
 |\langle W_nq,W_{n'}q'\rangle|
   &\ll_s C_n C_{n'}e^{-c_s|(\mathsf A(n-n'))_i|}
                \|q\|_{H^s}\|q'\|_{H^s}.
 \label{lattice-cross}
\end{align}

Suppose \(E_iq=0\) for all \(i\in S\). With \(n_I=n'_I\) and
\(S\ne\varnothing\), some \(i\in S\) has
\[
   |(\mathsf A(n-n'))_i|\gg\|n_S-n'_S\|_\infty .
\]
Indeed the principal submatrix on \(S\) is a positive definite
Gram matrix of simple roots times a positive diagonal matrix.
Choose \(i\) separately for each pair in \eqref{lattice-cross}.
The exponential on the difference of integer vectors is summable.
By Young's inequality, for each fixed \(n_I\),
\begin{equation}\label{lattice-partial}
   \left\|\sum_{n_S} W_nq\right\|_2
      \ll_s\left(\sum_{n_S}C_n^2\right)^{1/2}\|q\|_{H^s}.
\end{equation}
For \(S=\varnothing\) this is \eqref{lattice-single}, with \(L^2\)
input. With \(S\) all coordinates and \(c_g=a(g)e^{D(g)/2}\)
this~proves~\eqref{lattice-centered}.

\subsection{Twists and the singular multiplier}

Keep these \(c_g\). Allow \(u_{g,j}\) also to depend on \(t_j\),
with the same type of polynomial bound for derivatives up to
order two on \([-2,2]\). Let
\[
         W(t)q=\sum_n e^{\,\mathrm i t\cdot n}W_nq ,
\]
where the dependence of \(W_n\) on \(t_I\) is implicit.
For \(0<R\le1\) we claim
\begin{equation}\label{lattice-mixed}
 \int_{[-R,R]^r}\|W(t)q\|_2^2\,dt
      \ll_s R^{|S|}\mathcal N(a)^2\|q\|_{H^s}^2
       \quad (E_iq=0,\ i\in S).
\end{equation}
Fix \(t_S\). For each \(n_I\) sum first in \(n_S\), including the
phases in \(t_S\). Multiply by a smooth cutoff in \(t_I\) supported
in \((-2,2)^I\) and equal to one on \([-1,1]^I\). Before modulation
by \(e^{\,\mathrm i t_I\cdot n_I}\) every mixed derivative up to two
per variable satisfies \eqref{lattice-partial}, since each factor
uses just its own variable. Integration by parts bounds the \(L^2(X)\)
norm of the Fourier coefficient at \(m'\in\mathbb Z^I\) on the
\(2\pi\)-periodic cube by
\[
 C_s\prod_{j\in I}(1+|m'_j|)^{-2}
       \left(\sum_{n_S}C_n^2\right)^{1/2}\|q\|_{H^s}.
\]
Modulation translates coefficients by \(n_I\). Summing in \(n_I\),
applying Young's inequality for the displayed summable kernel and
Parseval, and integrating in \(t_S\) give \eqref{lattice-mixed}.
When \(I\) is empty this is the pointwise estimate
\eqref{lattice-partial} integrated over the cube. When \(S\) is
empty the proof uses only \eqref{lattice-single}, so \(L^2\) input
suffices. The choice \(u_{g,j}=e^{-\mathrm i t_j\delta_j(g,x)}\)
in this latter case proves \eqref{lattice-twist}.

To prove \eqref{lattice-singular}, expand the product of factors
\[
 e^{-\mathrm i t_j\delta_j}
     =1+t_j u_{g,j},\qquad
 u_{g,j}=-\mathrm i\delta_j\int_0^1 e^{-\mathrm i v t_j\delta_j}\,dv .
\]
The required derivative bounds are polynomial in the deficits.
The constant term has the pointwise bound \eqref{lattice-partial}
with \(S\) all coordinates, and \(|d|^{-2}\) is integrable. In a
term using a nonempty set \(I\) of remainders take \(S=I^c\).
On \(R/2\le |t|_\infty\le R\), the integral of its squared norm
divided by \(|d|^2\) is at most
\[
          C_{s,c}R^{2|I|+|S|-4}\mathcal N(a)^2\|q\|_{H^s}^2
\]
by \eqref{lattice-mixed} and the explicit powers of \(t_j\).
The exponent \(r+|I|-4\) is positive even for \(r=4\).
Summing dyadically from \(R=h\) and combining the finitely many terms
finishes the proof of Proposition~\ref{lattice-translate}.

\section{An analytic correction near the pole}\label{lattice-correction}

Fix \(s\) from Corollary~\ref{lattice-inverse}. For a finite probability
on pairs \((j,g)\), \(j\ge1\), write
\[
  \mu_z(g)=\sum_{j\ge1} z^j\mu(j,g),\qquad
  T^\mu(z,t)=A_t(\mu_z),\qquad
  \tau=\sup_{\mathcal D}\|T^\mu-T^\omega\|_{H^s\to H^s}.
\]
We continue to distinguish the law on pairs from its group marginal
\(\mu_1\). For now assume \(\tau\) is small and \(\mu_1\) generates
\(\Gamma\) as a semigroup. Proposition~\ref{lattice-identity} supplies
such laws for arbitrarily small \(\tau\).

\subsection{Removing every proper marginal}

\begin{lemma}\label{lattice-correct}
In a fixed complex neighborhood of \((1,0)\) there are holomorphic
\(w\in\mathcal W\cap H^s\) and \(d\in\mathbb C\) for which
\begin{equation}\label{lattice-defect}
  F=1+w,\qquad E=(I-T^\mu(z,t))F-d B(z,t)\in\mathcal C\cap H^s .
\end{equation}
They satisfy \(d(1,0)=0\) and
\begin{equation}\label{lattice-small}
 \|w\|_{H^s}+|d-(1-z\lambda(t))|+\|E\|_{H^s}\ll\tau .
\end{equation}
The bounds hold also for derivatives of any fixed order of these
three differences on a smaller neighborhood.
\end{lemma}

\begin{proof}
The equations \(\int E\,dm=0\) and \(QE=0\) are equivalent to
the required membership by \eqref{lattice-spaces}. At the reference
law and \((1,0)\), the linear part in the variables \((d,w)\)
has block matrix
\[
  \begin{pmatrix}
   -\int B(1,0)\,dm &0\\
   -QB(1,0)& Q(I-T^\omega(1,0))|_{\mathcal W\cap H^s}
  \end{pmatrix}.
\]
The top right entry vanishes by preservation of integrals. The
diagonal entries are invertible by \eqref{lattice-refeq} and
Corollary~\ref{lattice-inverse}. On a sufficiently small closed
complex neighborhood inside \(\mathcal D\), the reference system
therefore has a uniformly bounded inverse, and the same holds in
a neighborhood of this set for \(\tau\) sufficiently small.
The inverse depends holomorphically on the parameters by the
Neumann series. The reference solution on this set is
\((1-z\lambda(t),0)\) by \eqref{lattice-refeq}. Substitution in
the perturbed system costs \(O(\tau)\), which gives
\eqref{lattice-small}. Apply Cauchy's inequalities for derivatives.
Finally at \((1,0)\) the operator \(T^\mu\) preserves integrals,
so \(\int E\,dm=0\) and \(\int B\,dm>0\) force \(d(1,0)=0\).
\end{proof}

For real \(z,t\), replacing \(t\) by \(-t\) conjugates each of
\(F,d,E\) by uniqueness, since all subspaces and projections are
defined over the reals. Choose \(\delta_0\in(0,1/2)\) and
\(h\in(0,1]\) small, so that for real \(1-\delta_0\le z\le1\) the
cube \(U=[-h,h]^r\) is inside the neighborhood of the lemma with
a larger complex polydisk in \(t\) still available. Then
\begin{equation}\label{lattice-pole}
 |d(z,t)|\gg 1-z+|t|^2+|v_z\cdot t|,\qquad
       v_z=zv+O(\tau),\quad |v_z|\gg1 .
\end{equation}
Indeed the real part of \(d-(1-z\lambda)\) is even in \(t\) and
vanishes at \((1,0)\). Its absolute value is at most
\(C\tau(1-z+|t|^2)\) by the derivative bounds. By
\eqref{lattice-drift} the real part of \(d\) is therefore bounded
below by a positive multiple of \(1-z+|t|^2\). The imaginary part
is \(-v_z\cdot t+O(|t|^2)\), which yields the last term of
\eqref{lattice-pole} using the real part bound.

In particular
\begin{equation}\label{lattice-integrable}
          \sup_{1-\delta_0\le z\le1}\int_U|d(z,t)|^{-2}\,dt<\infty .
\end{equation}
In orthogonal coordinates \(t=(u,y)\) with \(u\) along \(v_z\),
the integral in \(u\) is bounded by a constant times
\((1-z+|y|^2)^{-1}\), by integration of
\((1-z+|y|^2+|u|)^{-2}\). This is uniformly integrable on bounded
sets of \(\mathbb R^{r-1}\) since \(r-1>2\).

For \(0\le z<1-\delta_0\) instead take
\[
        F=1,\qquad d=1-z\lambda(t),\qquad
        E=(T^\omega(z,t)-T^\mu(z,t))1 .
\]
Then \((I-T^\mu)F=dB+E\) still holds,
\(\|E\|_{H^s}\le C\tau\) on the larger complex \(t\)-polydisk,
and \(|d|\ge\delta_0\) for real \(t\). We do not require centering
or agreement of the two choices at the interface.

\subsection{Upper and lower bounds}

Use \(\|\cdot\|_U\) for the norm on \(L^2(U\times X,dt\,dm)\).
For all \(0\le z<1\) and all finite complex arrays \(a\), we have
\begin{align}
       \|F/d\|_U&\ll1,\nonumber\\
       \|A_t(a)E/d\|_U&\ll\tau\mathcal N(a),\nonumber\\
       \|A_t(a)F/d\|_U&\ll(1-z)^{-1}\mathcal N(a).
 \label{lattice-upper}
\end{align}
The first bound follows from uniform boundedness of \(F\) in
\(L^2(X)\) and
\eqref{lattice-integrable}. For the second, expand \(E\) at \(t=0\)
as \(\sum_\alpha t^\alpha E_\alpha(z)\). On a polydisk of radius
\(h_1>h\) independent of \(\mu,z\) we have the bound \(C\tau\), so
\[
          \sum_\alpha h^{|\alpha|}\|E_\alpha(z)\|_{H^s}
                   \le C\tau(1-h/h_1)^{-r}.
\]
For \(z\ge1-\delta_0\) each coefficient belongs to \(\mathcal C\),
and \eqref{lattice-singular} applies with uniform constants by
\eqref{lattice-pole} and \eqref{lattice-integrable}. For smaller
\(z\) apply \eqref{lattice-twist} and \(|d|\ge\delta_0\).
Sum by the triangle inequality. The third bound follows by the
same expansion for \(F\), using \eqref{lattice-twist} and
\(|d|\gg1-z\) in both ranges.

Reduce \(h\) if necessary so that \(|\psi(t)|\ge1/2\) on \(U\).
Define the product tent
\[
          \chi(t)=\prod_{i=1}^r(1-|t_i|/h)_+,\qquad
          \|H\|_\chi^2=\int_U\|H(t,\cdot)\|_2^2\chi(t)\,dt .
\]
Its Fourier transform
\(\widehat\chi(\xi)=\int e^{\,\mathrm i t\cdot\xi}\chi(t)\,dt\)
is nonnegative since each factor is a rescaled convolution square
of a symmetric interval indicator.

\begin{lemma}\label{lattice-tent}
For \(0\le z\le1\) and each finite nonnegative array \(a\),
\[
                \|A_t(a)B(z,t)\|_\chi\ge c_h\mathcal N(a)
\]
with \(c_h>0\) independent of \(z,a\).
\end{lemma}

\begin{proof}
Multiply the defining series for \(B\) by \(\psi(t)\) to obtain
\[
 \psi(t) A_t(a) B(z,t)
  =\sum_{j\ge0}z^j\sum_g a(g)
          \int_G (R^jp)(y)\pi_t(gy)1\,dy .
\]
The \(\chi\)-inner product of two vectors \(\pi_t(u)1,\pi_t(v)1\)
in this sum equals
\[
        \int_X J_u J_v\,
          \widehat\chi(b_u-b_v)\,dm\ge0 .
\]
In any finite truncation all the position integrals have compact
support, so we can expand the squared norm and retain just the
\(j=j'=0\) terms. The retained vector before squaring is
\(A_t(a)V_0(t)=\psi(t)A_t(a)1\). The limit in the tent norm holds by
Proposition~\ref{lattice-identity} and finiteness of \(a\).
Since \(1/2\le|\psi(t)|\le1\),
\begin{align*}
 \|A_t(a)B\|_\chi^2
  &\ge\|\psi(t) A_t(a)B\|_\chi^2
   \ge \|\psi(t) A_t(a)1\|_\chi^2\\
  &\ge\tfrac14\|A_t(a)1\|_\chi^2\\
  &\ge\tfrac14\widehat\chi(0)\sum_g a(g)^2\int_X J_g^2\,dm .
\end{align*}
The last step keeps the diagonal using the same nonnegativity.
Now apply \eqref{lattice-diagonal}. In particular this lower
bound uses no uniform pointwise control of \(B\) in finite volume.
\end{proof}

\section{The Green function and the hitting density}\label{lattice-finish}

\subsection{Continuation of the discount}

Fix the radii and all constants in Section~\ref{lattice-correction}
before further restricting \(\tau\). For an array on \(\Gamma\) use
the convention
\((a*b)(g)=\sum_u a(u)b(u^{-1}g)\) and
\(\mu_z^{*0}=\mathbf1_{\{e\}}\). Put
\[
        a_N(z)=\sum_{n=0}^N\mu_z^{*n},\qquad
        a_\infty(z)=\sum_{n\ge0}\mu_z^{*n}
\]
for \(0\le z\le1\), allowing infinite entries in the second sum.

\begin{proposition}\label{lattice-green}
For sufficiently small \(\tau\), the Green function
\(G_{\mu_1}=a_\infty(1)\) satisfies
\[
          \mathcal N(G_{\mu_1})^2
            =\sum_{g\in\Gamma} e^{D(g)}G_{\mu_1}(g)^2\le C
\]
with a constant independent of the finite labeled law.
\end{proposition}

\begin{proof}
For \(z<1\), apply \(A_t(a_N(z))/d\) to
\((I-T^\mu)F=d B+E\). The representation law gives the finite-sum
identity
\begin{align*}
 A_t(a_N(z))B
  &=F/d-A_t(\mu_z^{*(N+1)})F/d\\
  &\quad -A_t(a_N(z))E/d .
\end{align*}
Take the tent norm, using Lemma~\ref{lattice-tent} on the left and
\eqref{lattice-upper} on the right. Choose \(\tau\) small enough
that the last term is bounded by
\((c_h/2)\mathcal N(a_N(z))\). This gives fixed positive \(C_1,C_2\)
with
\begin{equation}\label{lattice-finite}
   \mathcal N(a_N(z))\le C_1+
      \frac{C_2}{1-z}\mathcal N(\mu_z^{*(N+1)}).
\end{equation}
This inequality has used no convergence of the Green series.

By positivity, the values of \(z\in[0,1]\) for which
\(\mathcal N(a_\infty(z))<\infty\) form an initial interval.
It has positive length. Indeed if \(D_{\max}\) is the largest
step length on the support, then
\[
        \mathcal N(\mu_z^{*n})\le z^n e^{nD_{\max}/2}
\]
by subadditivity, the mass bound \(\|\mu_z\|_1\le z\) and
\(\|\cdot\|_{\ell^2}\le\|\cdot\|_{\ell^1}\).
For each \(z<1\) in this interval,
\(\mathcal N(\mu_z^{*(N+1)})\to0\) by domination by \(a_\infty(z)\)
in weighted \(\ell^2\). Equation~\eqref{lattice-finite} gives
\(\mathcal N(a_\infty(z))\le C_1\). By monotone convergence this
holds also at the supremum \(z_*\) of the interval.

Suppose \(z_*<1\) and take \(z_*<z<(1+z_*)/2\). Then
\(\mathcal N(a_N(z))\to\infty\), so \eqref{lattice-finite} implies
for every sufficiently large \(N\)
\[
  \mathcal N(\mu_z^{*(N+1)})\ge c\,\mathcal N(a_N(z)),\qquad
                           c=(1-z_*)/(4C_2)>0 .
\]
Positivity yields
\[
  \mathcal N(a_{N+1}(z))^2
                \ge(1+c^2)\mathcal N(a_N(z))^2 .
\]
On the other hand, for a largest time label \(L\), each entry of
\(a_N\) is a polynomial of degree at most \(LN\) with nonnegative
coefficients. Hence
\[
     \mathcal N(a_N(z))\le (z/z_*)^{LN}\mathcal N(a_N(z_*))
                         \le C_1 (z/z_*)^{LN}.
\]
The lower growth rate is independent of the choice of \(z\) in
the indicated interval. Taking \(z\) so close to \(z_*\) that
\((z/z_*)^{2L}<1+c^2\) gives a contradiction. Thus \(z_*=1\).
\end{proof}

\subsection{Passing from the corrected density to a probability}

Let \(T=T^\mu(1,0)\), \(F_0=F(1,0)\) and
\(q=E(1,0)=(I-T)F_0\), using \(d(1,0)=0\).
These functions are real, \(\int F_0\,dm=1\), \(q\in\mathcal C\),
and \(\|F_0-1\|_{H^s}+\|q\|_{H^s}\ll\tau\).
By Proposition~\ref{lattice-green}, \(a_N(1)\to G_{\mu_1}\)
in the weighted norm \(\mathcal N\). Applying
\eqref{lattice-centered} to differences of finite arrays proves that
\[
           F_0-T^{N+1}F_0=A_0(a_N(1))q
\]
converges in \(L^2\) to a function of norm \(O(\tau)\).
It follows that \(T^{N+1}F_0\) converges in \(L^2\) to \(f\) with
\[
                 Tf=f,\qquad \int_X f\,dm=1,\qquad
                     \|f-1\|_2\ll\tau .
\]
Here \(T\) is bounded by finite support and preserves integrals.

The inequality \(T|f|\ge|f|\) is an equality by integration. Thus
both parts of the Jordan decomposition are stationary densities.
If the negative part had positive mass, normalization of the two
parts would give distinct stationary probabilities, contrary to
uniqueness. Hence \(f\ge0\), and \(f\,dm\) is the hitting measure.

For \(A_f=\{x:f(x)>0\}\), stationarity gives
\(g A_f\subset A_f\) modulo null sets for each \(g\) in the support,
since \(J_g>0\). Semigroup generation and nonsingularity therefore
give invariance under \(\Gamma\) modulo null sets. The pullback of
\(\mathbf 1_{A_f}\) by \(g\mapsto gP\) descends to \(L^2(Y)\)
and is invariant under right translation by \(A\). For each
restricted root group and each element \(u\) of it there are
\(a_n\in A\) with \(a_n u a_n^{-1}\to e\). Strong continuity and
unitarity give invariance of this vector under \(u\), since the
norm of its translation difference is unchanged by such conjugation.
The root spaces generate \(\mathfrak g\). Indeed the subalgebra
they generate is normalized by the zero root space, hence is an
ideal, and it meets every simple factor nontrivially since none
is compact. Connectedness gives invariance under \(G\), thus
constancy on \(Y\). The flag projection is a smooth submersion,
and \(\int f\,dm=1\), so \(m(A_f)=1\).

\subsection{Choice of the finite law and the central lift}

Choose the upper bound for \(\tau\) small enough also to ensure the
strict inequality in \eqref{lattice-goal}. By
Proposition~\ref{lattice-identity} a sufficiently long normalized
truncation meets the bound strictly. Its group marginal is symmetric
and contains the prescribed set and the identity in its support.
A variation of the weights on this finite group support lifts to
a variation of the law on pairs by keeping the conditional distribution
of \(j\) given \(g\) fixed. Since the sums defining \(T^\mu\) are
finite, this changes the operators continuously in the uniform norm
on \(\mathcal D\). The strict bound therefore persists on a relatively
open neighborhood with all support weights positive. Approximate the
masses of the inversion orbits by positive rationals summing to one,
then divide each orbit mass equally between its members. This yields
the required symmetric rational law inside that neighborhood.

Finally split each weight equally over all its lifts in the original
lattice under the projection to the adjoint group. This keeps
rationality, symmetry and the entire flag law. The support includes
every kernel element because \(e\) is present downstairs. Any word
in the image lifts, and the possible discrepancy is a kernel element,
so the support generates the original lattice as a semigroup. The
prescribed finite subset is included by using its projection at the
start. Small changes of weights upstairs give small changes downstairs
by summation over the lifts. This proves Theorem~\ref{lattice-main}.

\section*{Use of AI}
The proofs in this paper were developed mainly by GPT~6.3 Astra, with Gemini Neon.
Claude (Anthropic) wrote or revised this text. GPT 6.3 Astra and Claude wrote the Lean formalization.
The author directed the work through custom agentic tooling and has little to no
understanding of the details of the proofs. The paper has been checked by
independent AI referees but has not undergone human review.
Lean checks the proof of the theorems as they are stated in Lean, but it does
not check that those statements are equivalent to the results in this paper.
The Lean code is at \url{https://github.com/shok-ing/maths-2026/tree/main/lean/lattice-hitting-measures}.
Lemmas~\ref{lattice-loss}, \ref{lattice-weyl}, \ref{lattice-count},
\ref{lattice-poincare} and~\ref{lattice-profile} and
Proposition~\ref{lattice-translate} are proved in Lean with no
hypotheses. Theorem~\ref{lattice-main}, Corollary~\ref{lattice-classification}
and the other eight numbered results are proved in Lean from some of
the following published theorems, stated as hypotheses: the decay of matrix coefficients of
Kleinbock and Margulis, a strong spectral gap, finite generation of
lattices, Borel density and the boundary theory of Benoist and Quint.
Corollary~\ref{lattice-classification} uses property~(T) in place of the
strong spectral gap and, for one implication, the theorem of Kim and
Zimmer, which is a preprint. The Lean code states
these inputs explicitly as hypotheses.

\end{document}